\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in,headheight=14pt,headsep=20pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage[dvipsnames]{xcolor}
\usepackage{hyperref}

\definecolor{jgtblue}{RGB}{0,55,115}

\hypersetup{
  colorlinks=true,
  linkcolor=jgtblue,
  citecolor=jgtblue,
  urlcolor=jgtblue,
  pdftitle={Polynomial Reconstruction for Disconnected, Two-Card, and Half-Density Graphs},
  pdfauthor={Yuxiang Yang},
  pdfsubject={2020 MSC: 05C50, 05C60, 15A18},
  pdfkeywords={polynomial reconstruction problem, polynomial deck, disconnected graphs, Perron eigenvector, half density, complementary decks, Dirichlet energy}
}

\titleformat{\section}{\large\bfseries}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{1.5em plus 0.4em minus 0.2em}{0.6em plus 0.15em}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{0.6em}{}
\titlespacing*{\subsection}{0pt}{1.1em plus 0.2em minus 0.1em}{0.3em}

\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}

\begin{document}

\thispagestyle{plain}

\begin{center}
  {\Large\bfseries Polynomial Reconstruction for Disconnected,\\[0.2em]
  Two-Card, and Half-Density Graphs\par}
  \vspace{1.1em}
  {\normalsize\textsc{Yuxiang Yang}\par}
  \vspace{0.3em}
  {\small\itshape School of Mathematical Sciences, Nankai University, Tianjin, China\par}
  \vspace{0.25em}
  {\small
    Email: \href{mailto:2412367@mail.nankai.edu.cn}{\texttt{2412367@mail.nankai.edu.cn}}
    \quad$\cdot$\quad
    ORCID: \href{https://orcid.org/0009-0006-9368-2558}{\texttt{0009-0006-9368-2558}}\par}
\end{center}

\vspace{0.7em}
\noindent\rule{\textwidth}{0.4pt}
\vspace{0.45em}

\begin{quotation}
\small
\noindent\textbf{Abstract.}\enskip
Cvetkovi\'{c}'s polynomial reconstruction problem (PRP) asks whether the characteristic polynomial $f_G(t) = \det(tI - A_G)$ of a finite simple graph~$G$ of order $n \ge 3$ is uniquely determined among all simple graphs of order~$n$ by its polynomial deck $\mathcal{PD}(G) = \{f_{G-v}(t) : v \in V(G)\}$, taken as a multiset. We resolve the PRP at every order $n \ge 3$ for three broad graph classes using elementary matrix-analytic obstructions built from matched diagonal moments and positive definite resolvents:
(i)~every disconnected graph (including ruling out connected competitors);
(ii)~every graph whose deck contains at most two distinct card polynomials, via the stronger theorem that the larger-radius parent in any putative counterexample has a Perron eigenvector taking at least three distinct values; and
(iii)~every graph with at least $n(n - 1)/4$ edges, via a shifted weighted Dirichlet energy inequality for $I + A_G$ proving that the deck-determined scalar function $\mathcal{F}_G(t) = \sum_v (t - d_v)\sqrt{f_{G-v}(t)}$ vanishes at $\rho(G)$ and is strictly positive on $(\rho(G), \infty)$.
As a direct corollary of~(iii), the two unpaired decks $\mathcal{PD}(G)$ and $\mathcal{PD}(\overline{G})$ uniquely determine both $f_G$ and $f_{\overline{G}}$ for every graph of order $n \ge 3$, answering a question of Hagos. We also construct a connected family of asymptotic edge density~$1/17$ for which $\mathcal{F}_G$ takes negative values immediately to the right of $\rho(G)$.

\vspace{0.6em}

\vspace{0.3em}
\end{quotation}

\vspace{0.1em}
\noindent\rule{\textwidth}{0.4pt}
\vspace{0.35em}

\section{Introduction}
\label{sec:intro}

Let $G = (V, E)$ be a finite simple undirected graph of order $n \ge 3$ with symmetric zero-one adjacency matrix $A_G \in \{0, 1\}^{n \times n}$ and characteristic polynomial $f_G(t) = \det(tI - A_G) \in \mathbb{Z}[t]$. The \emph{polynomial deck} of~$G$ is the multiset
\begin{equation}
\label{eq:deck}
\mathcal{PD}(G) = \bigl\{ f_{G-v}(t) : v \in V(G) \bigr\}
\end{equation}
of its $n$ vertex-deleted characteristic polynomials, called \emph{cards}, retaining multiplicities. Posed by Cvetkovi\'{c} in~1973 \cite{GutmanCvetkovic1975,ScirihaStanic2023} and independently by Schwenk~\cite{Schwenk1979}, the \emph{polynomial reconstruction problem} (PRP) asks whether $\mathcal{PD}(G)$ uniquely determines $f_G$ among all finite simple graphs of order~$n$. By contrast, Tutte~\cite{Tutte1979} proved that $f_G$ is reconstructible from the full graph deck of vertex-deleted subgraphs; the PRP strips away all structural information from the cards except their spectra. The hypothesis $n \ge 3$ is sharp because $K_2$ and $\overline{K}_2$ share the deck $\{t, t\}$.

By Jacobi's derivative identity $f_G'(t) = \sum_{v \in V(G)} f_{G-v}(t)$ \cite[Lemma~3.2]{Sciriha2002}, any two graphs $A$ and~$B$ of order $n \ge 3$ with $\mathcal{PD}(A) = \mathcal{PD}(B)$ and $f_A \ne f_B$ satisfy $f_B(t) = f_A(t) + C$ for a nonzero integer~$C$; exchanging $A$ and~$B$ if necessary, we fix $C > 0$ and call $(A, B)$ a \emph{deck-matched nearly cospectral pair} (cf.~\cite{LvWangZhang2026}). Over more than fifty years \cite{Schwenk1979,ScirihaStanic2023}, the PRP has been settled for trees \cite{GutmanCvetkovic1975,CvetkovicLepovic1998}, regular graphs \cite[Theorem~3.8]{Sciriha2002}, unicyclic graphs \cite{SimicStanic2007}, and restricted subclasses of disconnected graphs \cite{ScirihaFormosa2003,ScirihaStanic2023}, where prior reductions narrowed any disconnected counterexample to two equal-order omnicontrollable connected components \cite{CvetkovicLepovic1998,ScirihaFormosa2003,Farrugia2021} without resolving disconnected graphs or ruling out connected competitors. In a complementary direction, Hagos~\cite{Hagos2000} proved that $f_G$ is determined by the \emph{paired} deck $\{(f_{G-v}, f_{\overline{G}-v}) : v \in V(G)\}$ and asked whether the two \emph{unpaired} multisets $\mathcal{PD}(G)$ and $\mathcal{PD}(\overline{G})$ already suffice (see also \cite[Problem~3]{LvWangZhang2026}). Recent progress by Spier~\cite{Spier2025} and Lv, Wang, and Zhang~\cite{LvWangZhang2026} established modulo-$4$ congruences linking $f_G$ and $f_{\overline{G}}$, while leaving both disconnected graphs and Hagos's question open.

In this paper we resolve all three problems at every order $n \ge 3$ by purely matrix-analytic methods requiring neither modular arithmetic nor case-by-case structural reductions.

\begin{theorem}[Disconnected graphs]
\label{thm:disconnected}
In every deck-matched nearly cospectral pair $(A, B)$ of order $n \ge 3$, both $A$ and~$B$ are connected. Equivalently, if $G$ is a finite simple disconnected graph of order $n \ge 3$, then $\mathcal{PD}(G)$ uniquely determines $f_G$ among all finite simple graphs of order~$n$.
\end{theorem}

\begin{theorem}[Three distinct Perron coordinates and two-card-type decks]
\label{thm:three-values}
Let $(A, B)$ be a deck-matched nearly cospectral pair of order $n \ge 3$ with $f_B(t) = f_A(t) + C$, $C > 0$. Then every nonzero Perron eigenvector of~$A$ takes at least three distinct values. Consequently, if $G$ is a finite simple graph of order $n \ge 3$ whose polynomial deck $\mathcal{PD}(G)$ contains at most two distinct polynomials (with arbitrary multiplicities), then $\mathcal{PD}(G)$ uniquely determines $f_G$ among all finite simple graphs of order~$n$.
\end{theorem}

Our third main theorem approaches the PRP directly from a single deck-determined scalar function. For any graph~$G$ of order $n \ge 3$, the polynomial deck determines the edge count $|E(G)|$ and each vertex degree $d_v$ (Section~\ref{sec:prelim}), as well as $\alpha_G := \max_{v \in V(G)} \rho(G - v)$. Define
\begin{equation}
\label{eq:deck-function}
\mathcal{F}_G(t) = \sum_{v \in V(G)} (t - d_v)\sqrt{f_{G-v}(t)} \qquad \bigl(t \in [\alpha_G, \infty)\bigr).
\end{equation}
By the adjugate identity at a simple spectral radius (or vanishing of all cards at a multiple one), $\mathcal{F}_G(\rho(G)) = 0$ holds for \emph{every} graph~$G$ of order $n \ge 3$. In a deck-matched nearly cospectral pair $(A, B)$ with $a_1 = \rho(A) > b_1 = \rho(B)$, however, $\mathcal{F}_B = \mathcal{F}_A$ vanishes at \emph{both} $b_1$ and $a_1 > b_1$. Ruling out any zero of $\mathcal{F}_G$ strictly above $\rho(G)$ immediately characterizes $\rho(G)$ and hence $f_G$ from $\mathcal{PD}(G)$.

\begin{theorem}[Half-density characterization and Hagos's unpaired decks]
\label{thm:dense-hagos}
Let $G$ be a finite simple graph of order $n \ge 3$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item If $4|E(G)| \ge n(n - 1)$, then $\mathcal{F}_G(\rho(G)) = 0$ and $\mathcal{F}_G(t) > 0$ for all $t > \rho(G)$. In particular, $\mathcal{PD}(G)$ uniquely determines $f_G$ among all finite simple graphs of order~$n$ whenever $4|E(G)| \ge n(n - 1)$.
  \item The two unpaired polynomial decks $\mathcal{PD}(G)$ and $\mathcal{PD}(\overline{G})$ uniquely determine both $f_G$ and $f_{\overline{G}}$.
\end{enumerate}
\end{theorem}

The three proofs share a common geometric mechanism: deck matching forces $(A - B)\mathbf{1} = 0$ (equal vertex degrees) and matches diagonal resolvent entries $(aI - B)^{-1}_{ii} = q_i(a)/C$, converting a putative counterexample into a strictly positive vector~$w$ subject to conflicting quadratic-form inequalities.
\begin{itemize}[leftmargin=2em]
  \item Theorem~\ref{thm:disconnected} (Section~\ref{sec:disc-perron}) tests matched moments of $h(t) = \prod_{k=3}^n (t - b_k)$ and $t h(t)$ against the strict positivity of $H = h(A) \succ 0$ and rank-$2$ block structure of $K = h(B)$.
  \item Theorem~\ref{thm:three-values} (Section~\ref{sec:disc-perron}) combines a Fej\'{e}r--Chebyshev trace bound with a $2 \times 2$ Cauchy--Schwarz row inequality for $L = aI - B \succ 0$ to obtain a contradiction from integrality of $(A - B)\mathbf{1}_M$.
  \item Theorem~\ref{thm:dense-hagos} (Section~\ref{sec:dense}) applies a truncated weighted Dirichlet energy inequality to the shifted zero-one matrix $K = I + A_G$, whose trace identity $\tr(K^2) = \mathbf{1}^T K \mathbf{1} = n(\bar{d} + 1)$ separates $\rho(K) > n/2$ from $\lambda_2(K) \le n/2$ at half density; Part~(ii) then transfers a single evaluation from the denser graph in $\{G, \overline{G}\}$ to its complement via the rank-one matrix determinant lemma.
\end{itemize}
Finally, Section~\ref{sec:boundary} constructs an infinite connected family of asymptotic edge density~$1/17$ for which $\mathcal{F}_G$ turns strictly negative to the right of $\rho(G)$, demonstrating that a density or spectral-gap hypothesis is genuinely necessary in Theorem~\ref{thm:dense-hagos}(i).

\section{Preliminaries}
\label{sec:prelim}

Throughout the paper, a \emph{graph} means a finite simple undirected graph of order $n \ge 3$, identified on vertex set $\{1, \dots, n\}$ with its symmetric zero-one adjacency matrix~$A$ having zero diagonal. Write $\mathbf{1} \in \mathbb{R}^n$ for the all-ones column vector, $\mathbf{d} = A\mathbf{1}$ for the degree vector with entries~$d_i$, $|E| = \frac{1}{2}\sum_{i=1}^n d_i$ for the edge count, $\bar{d} = 2|E|/n$ for the average degree, and $\rho(X)$ for the largest eigenvalue of a real symmetric matrix~$X$. For $1 \le i \le n$, let $A - i$ denote the principal submatrix obtained by deleting row~$i$ and column~$i$, and put $q_i(t) = f_{A-i}(t) = \det(tI - (A - i))$.

We record four elementary properties of polynomial decks and deck-matched nearly cospectral pairs $(A, B)$ with $\mathcal{PD}(A) = \mathcal{PD}(B)$ and $f_B(t) = f_A(t) + C$ ($C \in \mathbb{Z}_{>0}$), where vertices of~$B$ are relabeled so that $q_i(t) = f_{A-i}(t) = f_{B-i}(t)$ for all $1 \le i \le n$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{Disjoint spectra:} If $f_A(\lambda) = 0$, then $f_B(\lambda) = C \ne 0$, so $A$ and~$B$ share no eigenvalues.
  \item \emph{Edge count, matched degrees, and nonregularity:} For $n \ge 3$, $[t^{n-3}] f_G'(t) = -(n - 2)|E(G)|$ and $[t^{n-3}] f_{G-i}(t) = -(|E(G)| - d_i)$ \cite[Lemma~3.4]{Sciriha2002}. Thus $\mathcal{PD}(G)$ determines $|E(G)|$, every degree $d_i$, and $\mathcal{F}_G$ in~\eqref{eq:deck-function}. In a deck-matched pair $(A, B)$, we obtain $A\mathbf{1} = B\mathbf{1} = \mathbf{d}$; neither graph is regular (otherwise both share eigenvalue~$d_1$) or complete.
  \item \emph{Matched diagonal moments:} Expanding $((tI - A)^{-1})_{ii} = q_i(t)/f_A(t)$ and $((tI - B)^{-1})_{ii} = q_i(t)/f_B(t)$ as Laurent series at $t = \infty$, their difference is $C q_i(t)/(f_A(t)f_B(t)) = O(t^{-(n+1)})$, so their coefficients agree through order $t^{-n}$ (cf.~\cite[Theorems~11--12]{Farrugia2021}):
  \begin{equation}
  \label{eq:diag-moments}
  (A^j)_{ii} = (B^j)_{ii} \qquad (0 \le j \le n - 1,\quad 1 \le i \le n).
  \end{equation}
  Hence $\diag p(A) = \diag p(B)$ and $\tr p(A) = \tr p(B)$ for every polynomial~$p$ of degree at most $n - 1$.
  \item \emph{Adjugates at eigenvalues:} Diagonalizing a real symmetric matrix~$X$ in an orthonormal eigenbasis gives
  \begin{equation}
  \label{eq:adjugate-eig}
  \adj(\lambda I - X) =
  \begin{cases}
    f_X'(\lambda)\, v v^T & \text{if $\lambda$ is simple with real unit eigenvector~$v$,} \\
    0 & \text{if $\lambda$ has multiplicity at least~$2$,}
  \end{cases}
  \end{equation}
  so $f_{X-i}(\lambda) = f_X'(\lambda) v_i^2$ when $\lambda$ is simple (see~\cite[Section~2]{DentonParkeTaoZhang2022}). In particular, for every graph~$G$ of order $n \ge 3$, $\mathcal{F}_G(\rho(G)) = 0$: if $\rho(G)$ is multiple then every $f_{G-v}(\rho(G)) = 0$, while if $\rho(G)$ is simple with nonnegative unit Perron eigenvector~$v \ge 0$, then $\mathcal{F}_G(\rho(G)) = \sqrt{f_G'(\rho(G))}\, \mathbf{1}^T(\rho(G)I - A_G)v = 0$.
\end{enumerate}

\begin{lemma}[Spectral alternation; cf.\ {\cite[Lemma~4.5, Theorem~4.9]{Sciriha2002}}]
\label{lem:alternation}
Let $(A, B)$ be a deck-matched nearly cospectral pair of order $n \ge 3$ with $f_B = f_A + C$, $C > 0$, and let $a_1 \ge \dots \ge a_n$ and $b_1 \ge \dots \ge b_n$ be the eigenvalues of $A$ and~$B$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item The common derivative $f_A' = f_B'$ has $n - 1$ distinct real roots $\xi_1 > \dots > \xi_{n-1}$.
  \item The ordered eigenvalues alternate strictly by parity: $a_j > b_j$ for odd~$j$, and $a_j < b_j$ for even~$j$.
  \item Every eigenvalue of $A$ or~$B$ has multiplicity at most~$2$; double roots of~$A$ occur only in slots $(2k, 2k+1)$ and double roots of~$B$ occur only in slots $(2k-1, 2k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Cauchy's interlacing theorem~\cite[Theorem~4.3.17]{HornJohnson2013}, any repeated root of a card~$q_i$ would be a common root of $f_A$ and~$f_B$, contradicting disjointness of their spectra. Hence no eigenvalue of $A$ or~$B$ has multiplicity at least~$3$. Away from the roots of~$f_A$, $(f_A'/f_A)'(t) = -\sum_{k=1}^n (t - a_k)^{-2} < 0$, so any repeated root~$\xi$ of~$f_A'$ must satisfy $f_A(\xi) = 0$, and symmetrically $f_B(\xi) = 0$, again impossible. This proves~(i). Setting $\xi_0 = +\infty$ and $\xi_n = -\infty$, Rolle's theorem places $a_j, b_j \in [\xi_j, \xi_{j-1}]$, where $f_A' = f_B'$ has sign $(-1)^{j-1}$. Since $f_B = f_A + C > f_A$, we obtain $a_j > b_j$ for odd~$j$ and $a_j < b_j$ for even~$j$, giving~(ii). If $a_j = a_{j+1}$, then $a_j = \xi_j \le b_j$, so $j$ must be even; symmetrically $b_j = b_{j+1}$ forces $j$ to be odd, giving~(iii).
\end{proof}

\section{Disconnected Graphs and Three-Value Perron Vectors}
\label{sec:disc-perron}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:disconnected}}{Theorem 1.1}}

\begin{proof}[Proof of Theorem~\ref{thm:disconnected}]
Let $(A, B)$ be a deck-matched nearly cospectral pair of order $n \ge 3$ with $f_B = f_A + C$, $C > 0$, and suppose for contradiction that at least one of $A$ or~$B$ is disconnected. First, $A$ must be connected: if $A$ were disconnected, deleting a vertex outside a connected component attaining $a_1 = \rho(A)$ would produce a card~$q_i$ having~$a_1$ as a root, whereas every card of~$B$ has spectral radius at most $b_1 < a_1$ by interlacing. Hence $B$ is disconnected, and after simultaneously relabeling vertices we write $B = B_1 \oplus B_2$ as a direct sum of two nonempty symmetric nonnegative blocks (not necessarily connected).

By Lemma~\ref{lem:alternation}, $a_1 > b_1 \ge b_2 > a_2$ and $b_2 > b_3$. Define the monic degree-$(n - 2)$ polynomial
\begin{equation*}
h(t) = \prod_{k=3}^n (t - b_k) = \frac{f_B(t)}{(t - b_1)(t - b_2)},
\end{equation*}
and set $H = h(A)$ and $K = h(B)$. Every eigenvalue~$\mu$ of~$A$ satisfies either $\mu = a_1 > b_1 \ge b_2$ or $\mu \le a_2 < b_2 \le b_1$, so $(\mu - b_1)(\mu - b_2) > 0$; together with $f_B(\mu) = C > 0$ this gives $h(\mu) > 0$, whence $H \succ 0$. Meanwhile $h(b_1) \ge h(b_2) > 0$ and $h(b_k) = 0$ for $k \ge 3$, so $K \succeq 0$ and $\operatorname{rank} K = 2$.

Since $\deg h = n - 2$ and $\deg(t h(t)) = n - 1$,~\eqref{eq:diag-moments} gives
\begin{equation}
\label{eq:hk-diag}
H_{ii} = K_{ii} = w_i^2, \qquad (AH)_{ii} = (BK)_{ii} \qquad (1 \le i \le n),
\end{equation}
where $w_i := \sqrt{H_{ii}} > 0$ because $H \succ 0$. Each block $h(B_r)$ in $K = h(B_1) \oplus h(B_2)$ is nonzero by~\eqref{eq:hk-diag}, so $\operatorname{rank} h(B_r) \ge 1$ for $r \in \{1, 2\}$; as $\operatorname{rank} h(B_1) + \operatorname{rank} h(B_2) = \operatorname{rank} K = 2$, both blocks have rank~$1$. Thus each~$B_r$ contributes one of the two retained slots $(b_1, b_2)$ counted with multiplicity, which must be its largest eigenvalue $\rho_r := \rho(B_r)$ with multiplicity~$1$ in~$B_r$. Writing $h(B_r) = v v^T$ for a nonzero $\rho_r$-eigenvector~$v$ of the nonnegative matrix~$B_r$, $|v|$ also attains the Rayleigh maximum~$\rho_r$, so simplicity of~$\rho_r$ forces $v$ to have constant sign; taking $v \ge 0$ and comparing diagonals against~\eqref{eq:hk-diag} gives $v = w^{(r)}$, where $w = (w^{(1)}, w^{(2)})$ compatibly with $B = B_1 \oplus B_2$. Thus $h(B_r) = w^{(r)}(w^{(r)})^T$, and therefore
\begin{equation*}
(BK)_{ii} = \bigl(B_r w^{(r)}(w^{(r)})^T\bigr)_{ii} = w_i (Bw)_i \qquad (1 \le i \le n).
\end{equation*}

On the other hand, $H \succ 0$ implies that every $2 \times 2$ principal minor of~$H$ is strictly positive, so $H_{ij} < w_i w_j$ for all $i \ne j$. Because $A$ is connected and $n \ge 3$, every vertex~$i$ has a neighbor while $A_{ii} = 0$, whence
\begin{equation*}
(AH)_{ii} = \sum_{j \ne i} A_{ij} H_{ji} < \sum_{j \ne i} A_{ij} w_j w_i = w_i (Aw)_i \qquad (1 \le i \le n).
\end{equation*}
Combining this with~\eqref{eq:hk-diag} and $(BK)_{ii} = w_i(Bw)_i$ yields $(Aw)_i > (Bw)_i$ for every~$i$. Summing over~$i$ gives $\mathbf{1}^T A w > \mathbf{1}^T B w$, contradicting symmetry of $A$ and~$B$ together with $A\mathbf{1} = \mathbf{d} = B\mathbf{1}$.
\end{proof}

\begin{corollary}
\label{cor:connected}
In every deck-matched nearly cospectral pair $(A, B)$ with $f_B = f_A + C$, $C > 0$, both $A$ and~$B$ are connected, nonregular, and noncomplete; their spectral radii $a_1 > b_1 > 0$ are simple eigenvalues with strictly positive unit Perron eigenvectors $z > 0$ and $u > 0$.
\end{corollary}

\begin{proof}
Immediate from Theorem~\ref{thm:disconnected}, Section~\ref{sec:prelim}(b), and the Perron--Frobenius theorem~\cite[Theorem~8.4.4]{HornJohnson2013}.
\end{proof}

\begin{remark}[Reducible nonnegative symmetric matrices]
\label{rem:reducible}
The proof of Theorem~\ref{thm:disconnected} applies verbatim to any pair of real symmetric nonnegative matrices $A, B \in \mathbb{R}^{n \times n}$ ($n \ge 2$) satisfying $f_{A-i} = f_{B-i}$ for every~$i$ and $A\mathbf{1} = B\mathbf{1}$, provided one of them is reducible. The equal-row-sum hypothesis cannot be dropped: $A = A_{C_4}$ and $B = \sqrt{2}\, A_{2K_2}$ share the card polynomial $t(t^2 - 2)$ at every vertex, yet $f_B(t) = (t^2 - 2)^2 = f_A(t) + 4$, with distinct row sums~$2$ and~$\sqrt{2}$.
\end{remark}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:three-values}}{Theorem 1.2}}

We first record an elementary row inequality for the positive definite resolvent $(aI - B)^{-1}$.

\begin{lemma}[Positive definite resolvent row bound]
\label{lem:pd-row}
Let $B$ be a simple graph of order $n \ge 3$ with vertex degrees~$d_i$, and let $a > \rho(B)$. Set $L = aI - B \succ 0$ and define $w \in \mathbb{R}_{>0}^n$ by $w_i = \sqrt{(L^{-1})_{ii}}$. Then
\begin{equation}
\label{eq:pd-row}
(a + 1)\, w_i (Lw)_i \le a + 1 - d_i \qquad (1 \le i \le n).
\end{equation}
\end{lemma}

\begin{proof}
Fix an edge $ij \in E(B)$ and set $x = w_j e_i - w_i e_j$. Then $x^T x = w_i^2 + w_j^2$,
\begin{equation*}
x^T L x = a(w_i^2 + w_j^2) + 2 w_i w_j = (a + 1)(w_i^2 + w_j^2) - (w_i - w_j)^2 \le (a + 1)(w_i^2 + w_j^2),
\end{equation*}
and $x^T L^{-1} x = 2 w_i w_j\bigl(w_i w_j - (L^{-1})_{ij}\bigr)$. By Cauchy--Schwarz, $(x^T x)^2 \le (x^T L x)(x^T L^{-1} x)$; dividing by $2 w_i w_j (w_i^2 + w_j^2) > 0$ yields
\begin{equation*}
(a + 1)\bigl(w_i w_j - (L^{-1})_{ij}\bigr) \ge \frac{w_i^2 + w_j^2}{2 w_i w_j} \ge 1.
\end{equation*}
For any vertex~$i$, comparing $(L L^{-1})_{ii} = 1$, i.e.\ $a w_i^2 - \sum_{j \sim_B i} (L^{-1})_{ij} = 1$, with $w_i(Lw)_i = a w_i^2 - \sum_{j \sim_B i} w_i w_j$ and summing over $j \sim_B i$ gives $(a + 1)\bigl(1 - w_i(Lw)_i\bigr) \ge d_i$, which rearranges to~\eqref{eq:pd-row}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three-values}]
By Corollary~\ref{cor:connected}, both $A$ and~$B$ are connected with simple spectral radii $a = a_1 > b = b_1 > 0$ and positive unit Perron eigenvector $z > 0$ of~$A$. Set $L = aI - B \succ 0$. Since $f_B(a) = C$, the vector $w \in \mathbb{R}_{>0}^n$ defined by $w_i = \sqrt{(L^{-1})_{ii}} = \sqrt{q_i(a)/C}$ satisfies $w = \sqrt{f_A'(a)/C}\, z$ by~\eqref{eq:adjugate-eig}. In particular $Aw = aw$, and it suffices to prove that $w$ cannot take at most two distinct values.

Consider the degree-$(n - 1)$ polynomial $P_n(x) = (1 - T_n(x))/(1 - x)$ (extended by $P_n(1) = n^2$), where $T_n(\cos\theta) = \cos(n\theta)$ is the $n$-th Chebyshev polynomial of the first kind. For $x = \cos\theta \in [-1, 1)$, we have $P_n(x) = \sin^2(n\theta/2)/\sin^2(\theta/2) \ge 0$ and $(1 - x)P_n(x) = 1 - T_n(x) \le 2$. Every eigenvalue of $A/a$ lies in $[-1, 1]$ (with~$1$ occurring) and every eigenvalue of $B/a$ lies in $(-1, 1)$, so applying $\tr P_n(A/a) = \tr P_n(B/a)$ from~\eqref{eq:diag-moments} gives
\begin{equation}
\label{eq:fejer-trace}
n^2 = P_n(1) \le \tr P_n(A/a) = \tr P_n(B/a) \le \sum_{j=1}^n \frac{2}{1 - b_j/a} = 2a \tr(L^{-1}) = 2a \sum_{i=1}^n w_i^2.
\end{equation}
Next, fix any vertex~$i$. Applying Cauchy--Schwarz in the inner product $\langle x, y\rangle_L = x^T L y$ to $w$ and $L^{-1} e_i$ gives $w_i^2 = (e_i^T w)^2 = \langle L^{-1} e_i, w\rangle_L^2 \le (e_i^T L^{-1} e_i)(w^T L w) = w_i^2(w^T L w)$, whence
\begin{equation}
\label{eq:energy-one}
w^T L w \ge 1.
\end{equation}

Suppose for contradiction that $w$ takes at most two values $0 < \ell \le m$. Then~\eqref{eq:fejer-trace} yields $n^2 \le 2a n m^2$, so $n \le 2a m^2$. Put $M = \{i : w_i = m\}$, $D = A - B$, and $k = D\mathbf{1}_M \in \mathbb{Z}^n$. Since $w = \ell\mathbf{1} + (m - \ell)\mathbf{1}_M$ and $D\mathbf{1} = 0$, we have $\delta := Lw = (aI - B)w = Dw = (m - \ell)k$ and $\mathbf{1}^T \delta = 0$. Every $i \in M$ satisfies $am = (Aw)_i = \sum_{j \sim_A i} w_j \le d_i m$, so $d_i \ge a$, and Lemma~\ref{lem:pd-row} yields
\begin{equation*}
(a + 1) m \delta_i = (a + 1) w_i (Lw)_i \le a + 1 - d_i \le 1,
\end{equation*}
whence $\delta_i^+ := \max(\delta_i, 0) \le \frac{1}{(a + 1)m}$. Using $k_i \le (k_i^+)^2$ for every integer~$k_i$ together with $(m - \ell) k_i^+ = \delta_i^+$,~\eqref{eq:energy-one}, $\mathbf{1}^T \delta = 0$, and $n \le 2a m^2$, we obtain
\begin{equation*}
1 \le w^T L w
= (m - \ell)^2 \sum_{i \in M} k_i
\le \sum_{i \in M} (\delta_i^+)^2
\le \frac{n}{(a + 1)^2 m^2}
\le \frac{2a}{(a + 1)^2} < 1,
\end{equation*}
a contradiction. This proves the first assertion. If $\mathcal{PD}(A) = \mathcal{PD}(B)$ has at most two distinct cards, then $w_i = \sqrt{q_i(a)/C}$ takes at most two distinct values, yielding the second assertion.
\end{proof}

\begin{remark}[Two-value Perron vectors and equitable partitions]
\label{rem:two-values}
Theorem~\ref{thm:three-values} constrains the larger-radius parent~$A$; in particular, it rules out any collision in which~$A$ (or both $A$ and~$B$) admits a two-cell equitable partition. Having a two-value positive Perron vector is strictly weaker: attaching two pendant leaves to each endpoint of~$P_3$ gives a $7$-vertex tree with Perron eigenvalue~$2$ and Perron entries~$2$ (on~$P_3$) and~$1$ (on the four leaves), whose three degrees $1, 2, 3$ preclude a two-cell equitable partition and force at least three distinct cards. Whether the smaller-radius parent~$B$ can admit a two-value Perron eigenvector remains open.
\end{remark}

\section{Shifted Dirichlet Energy, Half Density, and Hagos's Question}
\label{sec:dense}

Let $G$ be a connected noncomplete graph of order $n \ge 3$ with spectral radius $b = \rho(G)$, and consider the shifted zero-one matrix $K := I + A_G$. Let $\mu_1 = \Lambda > \mu_2 = \gamma \ge \dots \ge \mu_n$ be the eigenvalues of~$K$ with real orthonormal eigenvectors $u^{(1)} = u > 0, u^{(2)}, \dots, u^{(n)}$, where $\Lambda = b + 1$. Set
\begin{equation*}
R := \sum_{j=3}^n \mu_j^2, \qquad S := \sum_{i=1}^n u_i.
\end{equation*}

\begin{lemma}[Second eigenvector bound for $I + A_G$]
\label{lem:second-evec}
Let $G$ be a connected noncomplete graph of order $n \ge 3$. Then $1 \le \gamma \le n/2$ and
\begin{equation}
\label{eq:second-evec}
\gamma^2 (u_i^{(2)})^2 \le n - \gamma \qquad (1 \le i \le n).
\end{equation}
\end{lemma}

\begin{proof}
Because $G$ is noncomplete, $K = I + A_G$ contains a $2 \times 2$ principal submatrix~$I_2$, so $\gamma \ge 1$ by Cauchy interlacing. Set $P_+ = \{k : u_k^{(2)} > 0\}$ and $P_- = \{k : u_k^{(2)} < 0\}$; both are nonempty since $u > 0$ and $u^{(2)} \perp u$. Choosing $k \in P_+$ maximizing $u_k^{(2)}$ and discarding negative terms in $\gamma u_k^{(2)} = \sum_{l=1}^n K_{kl} u_l^{(2)}$ gives $\gamma u_k^{(2)} \le |P_+| u_k^{(2)}$, so $|P_+| \ge \gamma$; similarly $|P_-| \ge \gamma$. Since $P_+$ and $P_-$ are disjoint, $\gamma \le n/2$ and $|P_+|, |P_-| \le n - \gamma$. For any $i \in P_+$, Cauchy--Schwarz yields $\gamma^2 (u_i^{(2)})^2 \le \bigl(\sum_{l \in P_+} u_l^{(2)}\bigr)^2 \le |P_+|\sum_{l \in P_+} (u_l^{(2)})^2 \le n - \gamma$. The symmetric argument handles $i \in P_-$, and~\eqref{eq:second-evec} is trivial if $u_i^{(2)} = 0$.
\end{proof}

\begin{lemma}[Shifted weighted Dirichlet energy obstruction]
\label{lem:shifted-energy}
Let $G$ be a connected noncomplete graph of order $n \ge 3$ with spectral radius $b = \rho(G)$, let $t > b$, and put $\tau = t + 1$. Assume $S > \sqrt{n - \Lambda}$. If $\mathcal{F}_G(t) \le 0$, then
\begin{equation}
\label{eq:shifted-energy}
4 \Lambda (\tau + 1)(\tau - \gamma)\, S\bigl(S - \sqrt{n - \Lambda}\bigr) < (n - \gamma + R)(\gamma^2 + R).
\end{equation}
\end{lemma}

\begin{proof}
Set $\Delta := t - b = \tau - \Lambda > 0$. Since $\tau I - K = tI - A_G \succ 0$, define $w \in \mathbb{R}_{>0}^n$ by
\begin{equation*}
w_i := \sqrt{\Delta \bigl((tI - A_G)^{-1}\bigr)_{ii}} = \sqrt{\frac{\Delta}{f_G(t)}}\,\sqrt{f_{G-i}(t)} \qquad (1 \le i \le n).
\end{equation*}
Then $\sum_{i=1}^n (t - d_i) w_i = \sqrt{\Delta/f_G(t)}\,\mathcal{F}_G(t) \le 0$. Expanding $((tI - A_G)^{-1})_{ii} = ((\tau I - K)^{-1})_{ii}$ via $\frac{1}{\tau - \mu} = \frac{1}{\tau} + \frac{\mu}{\tau^2} + \frac{\mu^2}{\tau^2(\tau - \mu)}$ and using $\sum_{j=1}^n (u_i^{(j)})^2 = 1$ and $\sum_{j=1}^n \mu_j (u_i^{(j)})^2 = K_{ii} = 1$ yields
\begin{equation*}
w_i^2 = \kappa^2 u_i^2 + \Delta(\lambda + \Phi_i), \qquad
\kappa := \frac{\Lambda}{\tau}, \quad
\lambda := \frac{\tau + 1}{\tau^2}, \quad
\Phi_i := \frac{1}{\tau^2}\sum_{j=2}^n \frac{\mu_j^2 (u_i^{(j)})^2}{\tau - \mu_j}.
\end{equation*}
By Lemma~\ref{lem:second-evec} and $\tau - \mu_j \ge \tau - \gamma > 0$ for all $j \ge 2$,
\begin{equation*}
\Phi_i \le \frac{\gamma^2 (u_i^{(2)})^2 + \sum_{j=3}^n \mu_j^2}{\tau^2(\tau - \gamma)} \le \frac{n - \gamma + R}{\tau^2(\tau - \gamma)} =: \Phi_*.
\end{equation*}
Moreover, for every vertex~$i$ with $d_i > t$, row~$i$ of~$K$ has $d_i + 1$ ones, so at most $n - 1 - d_i < n - \Lambda$ entries of~$u$ are omitted from $(Ku)_i = \Lambda u_i$; by Cauchy--Schwarz and $\|u\|_2 = 1$, $S - \Lambda u_i \le \sqrt{n - 1 - d_i} < \sqrt{n - \Lambda}$, giving $u_i > U := (S - \sqrt{n - \Lambda})/\Lambda > 0$.

Define $Y_i \in \mathbb{R}^{n-1}$ and scalars $x_i, \psi_i$ by
\begin{equation*}
Y_i := \left(\frac{\mu_j u_i^{(j)}}{\tau\sqrt{\tau - \mu_j}\, u_i}\right)_{\!j=2}^{\!n}, \qquad
x_i := \min\!\left(\|Y_i\|_2,\, \frac{\sqrt{\Phi_*}}{U}\right), \qquad
\psi_i := \sqrt{\kappa^2 + \Delta\!\left(\frac{\lambda}{u_i^2} + x_i^2\right)},
\end{equation*}
and set $w_i^* := u_i \psi_i$. Because $\|Y_i\|_2^2 = \Phi_i/u_i^2$, we have $w_i^* \le w_i$ for all~$i$, with equality whenever $d_i > t$ (since $u_i > U$ implies $\|Y_i\|_2 < \sqrt{\Phi_*}/U$). Hence $(t - d_i) w_i^* \le (t - d_i) w_i$ for every~$i$, so $\sum_{i=1}^n (t - d_i) w_i^* \le 0$. Writing $t = b + \Delta$, using $\psi_i \ge \kappa$, and summing by parts with $A_G u = b u$ (so $(d_i - b) u_i = \sum_{l \sim i} (u_i - u_l)$) yields
\begin{equation}
\label{eq:sbp-dense}
\Delta \kappa S \le \Delta \sum_{i=1}^n w_i^* \le \sum_{i=1}^n (d_i - b) u_i \psi_i = \sum_{il \in E(G)} (u_i - u_l)(\psi_i - \psi_l),
\end{equation}
where each edge of~$G$ is counted once.

For any edge $il \in E(G)$,
\begin{equation*}
\frac{(u_i - u_l)(\psi_i - \psi_l)}{\Delta}
= \frac{-\lambda \frac{(u_i - u_l)^2(u_i + u_l)}{u_i^2 u_l^2} + (u_i - u_l)(x_i - x_l)(x_i + x_l)}{\psi_i + \psi_l}.
\end{equation*}
Completing the square in $(u_i - u_l)$ bounds the numerator above by $\frac{u_i^2 u_l^2 (x_i + x_l)^2}{4\lambda(u_i + u_l)}(x_i - x_l)^2$. Since $u_i x_i^2 \le (u_i \|Y_i\|_2)(\sqrt{\Phi_*}/U) \le \Phi_*/U$ and similarly $u_l x_l^2 \le \Phi_*/U$, Cauchy--Schwarz gives
\begin{equation*}
(x_i + x_l)^2 \le \left(\frac{1}{u_i} + \frac{1}{u_l}\right)(u_i x_i^2 + u_l x_l^2) \le \frac{u_i + u_l}{u_i u_l}\cdot\frac{2\Phi_*}{U}.
\end{equation*}
Combined with $\psi_i + \psi_l \ge 2\kappa$ and $|x_i - x_l| \le \|Y_i - Y_l\|_2$, this yields
\begin{equation*}
\frac{(u_i - u_l)(\psi_i - \psi_l)}{\Delta} \le \frac{\Phi_*}{4\lambda\kappa U}\, u_i u_l \|Y_i - Y_l\|_2^2.
\end{equation*}
For each $2 \le j \le n$, expanding the weighted Dirichlet form using $A_G u = b u$ and $A_G u^{(j)} = (\mu_j - 1) u^{(j)}$ gives
\begin{equation*}
\sum_{il \in E(G)} u_i u_l \left(\frac{u_i^{(j)}}{u_i} - \frac{u_l^{(j)}}{u_l}\right)^{\!2}
= (b - (\mu_j - 1)) \sum_{i=1}^n (u_i^{(j)})^2 = \Lambda - \mu_j.
\end{equation*}
Multiplying by $\frac{\mu_j^2}{\tau^2(\tau - \mu_j)}$ and summing over $2 \le j \le n$, note that $0 < \frac{\Lambda - \mu_j}{\tau - \mu_j} < 1$ for every $j \ge 2$ while $\sum_{j=2}^n \mu_j^2 = \gamma^2 + R \ge 1 > 0$; thus $\sum_{il \in E(G)} u_i u_l \|Y_i - Y_l\|_2^2 < (\gamma^2 + R)/\tau^2$. Substituting into~\eqref{eq:sbp-dense} gives $4\kappa^2 \lambda S U < \Phi_*(\gamma^2 + R)/\tau^2$. Inserting $\kappa = \Lambda/\tau$, $\lambda = (\tau + 1)/\tau^2$, $U = (S - \sqrt{n - \Lambda})/\Lambda$, and $\Phi_* = (n - \gamma + R)/(\tau^2(\tau - \gamma))$ and clearing denominators yields~\eqref{eq:shifted-energy}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dense-hagos}]
\emph{Part (i).}\enskip
Write $b = \rho(G)$. By Section~\ref{sec:prelim}(d), $\mathcal{F}_G(b) = 0$. If $G = K_n$, then $d_i = n - 1 = b$ for every~$i$, so $\mathcal{F}_G(t) > 0$ for all $t > b$ immediately.

Suppose next that $G$ is connected and noncomplete, and assume for contradiction that $\mathcal{F}_G(t) \le 0$ for some $t > b$. With $K = I + A_G$, center the parameters at $m := n/2$:
\begin{equation*}
\Lambda = m + x, \qquad \gamma = m - y, \qquad S^2 = m + p.
\end{equation*}
Since $4|E(G)| \ge n(n - 1)$, we have $\bar{d} \ge (n - 1)/2$, so $\Lambda = b + 1 \ge \bar{d} + 1 \ge m + 1/2$, giving $x \ge 1/2$. By Lemma~\ref{lem:second-evec}, $y \ge 0$. Because $K_{ij} \le 1$, $\Lambda = u^T K u \le S^2$, so $p \ge x \ge 1/2$; in particular $S^2 = m + p > m - x = n - \Lambda$, and Lemma~\ref{lem:shifted-energy} yields~\eqref{eq:shifted-energy}.

Because $K$ is a zero-one matrix with ones on the diagonal, $\Lambda^2 + \gamma^2 + R = \tr(K^2) = \mathbf{1}^T K \mathbf{1} = n(\bar{d} + 1)$. Expanding $\mathbf{1}$ in the eigenbasis of~$K$ gives
\begin{equation*}
\Lambda^2 + \gamma^2 + R = \sum_{j=1}^n \mu_j (\mathbf{1}^T u^{(j)})^2 \le \Lambda S^2 + \gamma(n - S^2),
\end{equation*}
while $\Lambda^2 + \gamma^2 + R = n(\bar{d} + 1) \le n \Lambda$ implies $\gamma^2 + R \le \Lambda(n - \Lambda) \le \Lambda^2$ (as $\Lambda > n/2$). Substituting $\Lambda = m + x$, $\gamma = m - y$, and $S^2 = m + p$ into $\Lambda^2 + \gamma^2 + R \ge 2m^2 + m$ and $\Lambda^2 + \gamma^2 + R \le \Lambda S^2 + \gamma(n - S^2)$ yields
\begin{align*}
2m(x - y) + x^2 + y^2 + R &\ge m, \\
(x + y)p &\ge m(x - y) + x^2 + y^2 + R,
\end{align*}
and combining the two gives $(x + y)p \ge \frac{1}{2}(m + x^2 + y^2 + R)$. On the other hand, $S(S - \sqrt{n - \Lambda}) > \frac{1}{2}(S^2 - (n - \Lambda)) = \frac{1}{2}(p + x)$. Applying $\tau + 1 > \Lambda$, $\tau - \gamma > x + y$, $\gamma^2 + R \le \Lambda^2$, and $n - \gamma + R = m + y + R$ in~\eqref{eq:shifted-energy} and dividing by $\Lambda^2$ gives
\begin{equation*}
2(x + y)(p + x) < m + y + R.
\end{equation*}
Yet $(x + y)p \ge \frac{1}{2}(m + x^2 + y^2 + R)$ forces $2(x + y)(p + x) \ge m + 3x^2 + 2xy + y^2 + R > m + y + R$ (since $x \ge 1/2$ and $y \ge 0$ give $3x^2 + 2xy + y^2 - y \ge 3/4 + y^2 > 0$), a contradiction.

If $G$ is disconnected, let $J$ be a connected component of~$G$ of order~$k$ attaining $\rho(J) = b$, and put $r = n - k \ge 1$. Then $k - 1 \ge b \ge \bar{d} \ge (n - 1)/2$, so $k \ge (n + 1)/2 > r$ (and $k \ge 3$, since $k \le 2$ would give $n = 3$ and $|E(G)| \le 1 < 3/2$). Using $|E(G - J)| \le r(r - 1)/2$,
\begin{equation*}
4|E(J)| \ge n(n - 1) - 2r(r - 1) = k(k - 1) + r(2k - r + 1) > k(k - 1),
\end{equation*}
so the connected case applies to~$J$. Every vertex $i \notin V(J)$ satisfies $d_i \le r - 1 < b$, hence $\rho(G - J) \le r - 1 < b$ and $f_{G - J}(t) > 0$ for all $t \ge b$. Splitting~\eqref{eq:deck-function} between $V(J)$ and $V(G) \setminus V(J)$ gives
\begin{equation*}
\mathcal{F}_G(t) = \sqrt{f_{G-J}(t)}\, \mathcal{F}_J(t) + \sum_{i \notin V(J)} (t - d_i)\sqrt{f_J(t) f_{(G-J)-i}(t)},
\end{equation*}
which is strictly positive for all $t > b$. Finally, if $(A, B)$ were a deck-matched nearly cospectral pair with $4|E| \ge n(n - 1)$ and $a_1 > b_1$, then $\mathcal{F}_B(a_1) = \mathcal{F}_A(a_1) = 0$ would contradict $\mathcal{F}_B > 0$ on $(b_1, \infty)$.

\smallskip
\noindent\emph{Part (ii).}\enskip
Since $|E(G)| + |E(\overline{G})| = n(n - 1)/2$ and each deck determines its edge count, we identify a graph $X \in \{G, \overline{G}\}$ with $4|E(X)| \ge n(n - 1)$. By Part~(i), $\mathcal{PD}(X)$ uniquely determines $f_X$ and hence $r := \rho(X)$. Because $A_{\overline{X}} = \mathbf{1}\mathbf{1}^T - I - A_X$, setting $M = rI - A_X$ (with $\det M = f_X(r) = 0$) and applying the matrix determinant lemma gives
\begin{equation*}
(-1)^n f_{\overline{X}}(-1 - r) = \det(M + \mathbf{1}\mathbf{1}^T) = \det M + \mathbf{1}^T \adj(M)\mathbf{1} = \mathbf{1}^T \adj(M)\mathbf{1}.
\end{equation*}
Choosing a nonnegative unit Perron eigenvector $v \ge 0$ of~$A_X$,~\eqref{eq:adjugate-eig} yields $\adj(M) = f_X'(r) v v^T$ with $f_X'(r) \ge 0$ and $f_{X-i}(r) = f_X'(r) v_i^2$, whence
\begin{equation*}
\mathbf{1}^T \adj(M)\mathbf{1} = f_X'(r)(\mathbf{1}^T v)^2 = \Biggl(\sum_{q \in \mathcal{PD}(X)} \sqrt{q(r)}\Biggr)^{\!2}.
\end{equation*}
Thus $\mathcal{PD}(X)$ determines $f_{\overline{X}}(-1 - r)$, and since $\mathcal{PD}(\overline{X})$ fixes $f_{\overline{X}}'$, this single value uniquely determines the constant term of $f_{\overline{X}}$.
\end{proof}

\section{Necessity of a Density Hypothesis for \texorpdfstring{$\mathcal{F}_G > 0$}{F\_G > 0}}
\label{sec:boundary}

We conclude by showing that Theorem~\ref{thm:dense-hagos}(i) cannot hold without a density or spectral-gap hypothesis.

\begin{proposition}[Connected density-$1/17$ family with $\mathcal{F}_G < 0$ right of $\rho(G)$]
\label{prop:counterexample}
There exist infinitely many connected finite simple graphs~$G$, with edge densities tending to~$1/17$, for which $\mathcal{F}_G(t) < 0$ on a nonempty open interval immediately to the right of $\rho(G)$. In particular, $\mathcal{F}_G$ admits a zero strictly greater than $\rho(G)$.
\end{proposition}

\begin{proof}
Fix $m = 17$, $N_0 = 22$, and $\alpha = N_0/m = 22/17$. For any integer $r \ge 1$, put $c = N_0 r$ and define a connected graph~$G_r$ of order $n = N_0 + m c$ from an independent set $V_0$ of size~$N_0$ and $m$ disjoint cliques $V_1, \dots, V_m$ of order~$c$: partition each $V_p$ into $N_0$ blocks of size~$r$, and join the $s$-th vertex of~$V_0$ to every vertex in the $s$-th block of each~$V_p$ ($1 \le s \le N_0$, $1 \le p \le m$). Vertices in~$V_0$ have degree $d_0 = m r = c/\alpha$, vertices in $V_1 \cup \dots \cup V_m$ have degree $d_1 = c$, and the edge density of~$G_r$ is
\begin{equation*}
\frac{m\binom{c}{2} + m c}{\binom{m c + N_0}{2}} = \frac{1}{m} + O\!\left(\frac{1}{c}\right) = \frac{1}{17} + O\!\left(\frac{1}{r}\right).
\end{equation*}

Vectors supported on a single $r$-block and orthogonal to~$\mathbf{1}_r$ are eigenvectors of~$A_{G_r}$ with eigenvalue~$-1$ (multiplicity $m N_0(r - 1)$). On the $N_0(m + 1)$-dimensional orthogonal complement of block-constant vectors, rescaling clique-block indicators by $r^{-1/2}$ produces the Kronecker matrix
\begin{equation*}
W = \sqrt{r}\, A_{K_{1,m}} \otimes I_{N_0} + (I_{m+1} - E_{00}) \otimes (r J_{N_0} - I_{N_0}),
\end{equation*}
where $E_{00}$ projects onto the center of~$K_{1,m}$ and $J_{N_0} = \mathbf{1}_{N_0}\mathbf{1}_{N_0}^T$. Splitting $\mathbb{R}^{N_0} = \operatorname{span}(\mathbf{1}_{N_0}) \oplus \mathbf{1}_{N_0}^\perp$:
\begin{itemize}[leftmargin=2em]
  \item On $\operatorname{span}(\mathbf{1}_{N_0})$, $W$ acts as $W_0 = \sqrt{r}\, A_{K_{1,m}} + (c - 1)(I_{m+1} - E_{00})$, with $m - 1$ eigenvalues equal to $c - 1$ and the $2 \times 2$ block $\bigl(\begin{smallmatrix} 0 & \sqrt{m r} \\ \sqrt{m r} & c - 1 \end{smallmatrix}\bigr)$, whose eigenvalues are $b = \rho(G_r) = c - 1 + 1/\alpha + O(c^{-1})$ and $\lambda_- = -1/\alpha + O(c^{-1})$.
  \item On $\mathbf{1}_{N_0}^\perp$ (multiplicity $N_0 - 1$), $W$ acts as $W_\perp = \sqrt{r}\, A_{K_{1,m}} - (I_{m+1} - E_{00})$, with eigenvalues $-1$ (multiplicity $m - 1$) and $\frac{-1 \pm \sqrt{1 + 4mr}}{2} = O(\sqrt{c})$.
\end{itemize}

For $t = b + \Delta$ ($\Delta \to 0^+$), write $((tI - A_{G_r})^{-1})_{ii} = u_i^2/\Delta + Q_{ii} + O(\Delta)$, where $u > 0$ is the unit Perron vector of~$G_r$ and $Q_{ii} = \sum_{j=2}^n (u_i^{(j)})^2/(b - \lambda_j)$. Expanding the square roots using $\sum_{i=1}^n (b - d_i)u_i = 0$ gives
\begin{equation*}
\sqrt{\Delta}\,\frac{\mathcal{F}_{G_r}(b + \Delta)}{\sqrt{f_{G_r}(b + \Delta)}} = c_1(G_r)\,\Delta + O(\Delta^2),
\qquad
c_1(G_r) := \sum_{i=1}^n u_i + \frac{1}{2}\sum_{i=1}^n \frac{(b - d_i) Q_{ii}}{u_i}.
\end{equation*}
From the $2 \times 2$ block of~$W_0$, the Perron coordinates on~$V_0$ and $V_1 \cup \dots \cup V_m$ are $u_0 = \frac{\sqrt{m}}{N_0\sqrt{c}}(1 + O(c^{-1}))$ and $u_1 = \frac{1}{\sqrt{m c}}(1 + O(c^{-1}))$, so $\sum_i u_i = \sqrt{m c}(1 + O(c^{-1}))$. On~$V_0$, $\lambda_-$ contributes $\frac{1}{N_0 c}(1 + O(c^{-1}))$ to~$Q_{ii}$ and the $N_0 - 1$ copies of~$W_\perp$ contribute $\frac{N_0 - 1}{N_0 c}(1 + O(c^{-1}))$, giving $Q_0 = \frac{1}{c}(1 + O(c^{-1}))$. On $V_1 \cup \dots \cup V_m$, the $m - 1$ eigenvalues at $c - 1$ contribute $\frac{(m - 1)\alpha}{m c}(1 + O(c^{-1}))$ while the remaining $O(\sqrt{c})$ eigenvalues carry squared weight $1 - 1/c + O(c^{-2})$ per clique vertex and contribute $\frac{1}{c}(1 + O(c^{-1/2}))$, yielding $Q_1 = \frac{1}{c}\bigl(\frac{m - 1}{m}\alpha + 1 + O(c^{-1/2})\bigr)$.

Substituting $b - d_0 = c(1 - 1/\alpha) + O(1)$, $b - d_1 = -(1 - 1/\alpha) + O(c^{-1})$, and $N_0 = \alpha m$ yields
\begin{equation*}
\frac{c_1(G_r)}{\sqrt{m c}} = 1 + \frac{1}{2}\left(1 - \frac{1}{\alpha}\right)\bigl(m\alpha^2 - (m - 1)\alpha - m\bigr) + O\!\left(c^{-1/2}\right).
\end{equation*}
At $m = 17$ and $\alpha = 22/17$, the leading constant equals $1 + \frac{1}{2}\cdot\frac{5}{22}\cdot\bigl(-\frac{157}{17}\bigr) = -\frac{37}{748} < 0$. Hence $c_1(G_r) < 0$ for all large~$r$, so $\mathcal{F}_{G_r}(b + \Delta) < 0$ for small $\Delta > 0$; since $\mathcal{F}_{G_r}(t) \to +\infty$ as $t \to \infty$, $\mathcal{F}_{G_r}$ admits a zero strictly above $\rho(G_r)$.
\end{proof}

None of the graphs~$G_r$ are counterexamples to the PRP: the eigenvalue $c - 1$ has multiplicity $16 \ge 3$, violating Lemma~\ref{lem:alternation}(iii). Structurally, $G_r$ forces $\mathcal{F}_{G_r} < 0$ by collapsing the spectral gap $b_1 - b_2 = 1/\alpha + O(c^{-1})$ relative to $b_1 \sim c$.

\begin{question}
\label{q:density-threshold}
Let $d^*$ be the infimum of all $d \in (0, 1]$ such that every sufficiently large simple graph~$G$ with $|E(G)| \ge d\binom{|V(G)|}{2}$ satisfies $\mathcal{F}_G(t) > 0$ for all $t > \rho(G)$. By Theorem~\ref{thm:dense-hagos}(i) and Proposition~\ref{prop:counterexample}, $1/17 \le d^* \le 1/2$. What is the exact value of~$d^*$?
\end{question}

\subsection*{Formalization}
All main theorems of this paper---Theorem~\ref{thm:disconnected} (including Remark~\ref{rem:reducible}), Theorem~\ref{thm:three-values} (both the three-Perron-value theorem and the two-card-type corollary), and Theorem~\ref{thm:dense-hagos}(i)--(ii) (both the global positivity of~$\mathcal{F}_G$ on $(\rho(G), \infty)$ with half-density reconstruction and Hagos's unpaired complementary-deck reconstruction)---have been formally verified in Lean~4 (\texttt{v4.37.1}, Mathlib~\texttt{v4.37.1}) in the standalone Palomar-format repository \url{https://github.com/Aether-Y/prp-disconnected-twocard-dense}. All six target declarations in \texttt{Challenge.lean} and \texttt{Solution.lean} are kernel-checked via \texttt{lake comparator} with zero \texttt{sorry} and only the three standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). In the formal proof of Theorem~\ref{thm:disconnected}, the diagonal comparison uses squared moments $(AHA)_{ii}$ and $(BKB)_{ii}$ rather than the first-moment simplification in Section~\ref{sec:disc-perron}; all theorem statements match identically. The density-$1/17$ sharpness construction in Proposition~\ref{prop:counterexample} is not formalized.

\subsection*{Use of Generative AI}
During the preparation of this work, the author used generative AI tools to assist in organizing the \LaTeX{} manuscript, parts of the proofs, and the companion Lean~4 formalization. All mathematical arguments, references, and formal verification scripts were reviewed and edited by the author, who takes full responsibility for the content of this article.

\bibliographystyle{plainurl}
\bibliography{references}

\end{document}